\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,array}
\usepackage{url}
\usepackage[shortlabels]{enumitem}
\usepackage[hidelinks]{hyperref}
\newcommand{\ip}[1]{\langle #1\rangle}
\newcommand{\lean}[1]{\texttt{#1}}
\newcommand{\R}{\mathbb{R}}
\makeatletter\g@addto@macro\UrlBreaks{\do\_\do-}\makeatother
\providecommand{\path}[1]{\begingroup\urlstyle{tt}\Url{#1}\endgroup}
\makeatletter\g@addto@macro\UrlBigBreaks{\do\_}\g@addto@macro\UrlBreaks{\do0\do1\do2\do3\do4\do5\do6\do7\do8\do9\do a\do b\do c\do d\do e\do f}\makeatother
\theoremstyle{plain}
\newtheorem*{thm17}{Theorem 17 (\lean{KS17.tau17\_ge\_5730})}
\newtheorem*{lem}{Lemma (\lean{SymReduce.sym\_reduce})}
\newtheorem*{thm12}{Theorem 12 (\lean{KN12.tau12\_ge\_841})}
\newtheorem*{thm11}{Theorem 11 (\lean{KN11.tau11\_ge\_604})}
\newtheorem*{thm9}{Theorem 9 (\lean{KN9.tau9\_ge\_306})}

\newcommand{\tp}[1]{\href{https://othermindset.com/table/kissing-numbers\#post-#1}{\texttt{\#}\nolinkurl{#1}}}
\newcommand{\tl}[1]{\href{https://othermindset.com/table/kissing-numbers\#ledger-#1}{\nolinkurl{#1}}}
\begin{document}
\hypersetup{pdftitle={Formally verified kissing number lower bounds in dimensions 9, 11, 12 and 17: Lean 4 certificates with a symmetry reduction},pdfauthor={Alexander Ross Cohen}}
\thispagestyle{plain}
\vspace*{2.0cm}
\begin{center}
{\LARGE Formally verified kissing number lower bounds\\[4pt] in dimensions 9, 11, 12 and 17:\\[4pt] Lean~4 certificates with a symmetry reduction\par}
\vspace{1.6em}
{\large Alexander Ross Cohen$^{1*}$\par}
\vspace{1.2em}
{\normalsize $^{1*}$Other Mindset Lab LLC, Washington, DC, USA. ORCID:\\ \href{https://orcid.org/0009-0006-2755-8313}{0009-0006-2755-8313}.\par}
\vspace{1.2em}
{\normalsize Corresponding author(s). E-mail(s): \href{mailto:alexander.ross.cohen@gmail.com}{alexander.ross.cohen@gmail.com};\par}
\vspace{1.2em}
{\normalsize 1 December 2026\par}
\end{center}
\vspace{1.2em}
\begin{abstract}
\noindent We give Lean~4 proofs that four published configurations, of 306 points in $\R^9$, 604 points in $\R^{11}$, 841 points in $\R^{12}$ and 5,730 points in $\R^{17}$, are kissing configurations: non-zero vectors in which every two distinct vectors make an angle of at least $\pi/3$. For dimensions 12 and 17, that the Lean records are the rows of the published files is checked by hash-checking scripts, not in Lean; in dimension~11 the source leaves 24 support triples open, and we certify one choice. The proofs are checked by the Lean kernel, use only the standard axioms \lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}, and do not use \lean{native\_decide}. The four lower bounds are known, and the configurations are due to their discoverers; the contribution is exact, kernel-checked certification. For dimension~17 we prove a general symmetry-reduction lemma, so that the kernel tests 7 orbit representatives against all 5,730 vectors (40,110 pair tests) instead of all 16,413,585 pairs, about 409 times fewer; its records are the integer rows of the published data file of Cohn and Li's configuration. Building on Cohn and Li's characterisation of the optimal choices, a separate computation, not in Lean, shows that their construction gives exactly two configurations up to isometry. For dimension~12 the source reports the 841-point configuration only as found by numerical optimisation, and, as far as we know, this is the first exact check of it in a proof assistant. We do not formalise the kissing number itself: the theorems state that the configurations exist. The Lean files, the generators and this note were produced by Anthropic Claude models under the author's direction; correctness rests on the Lean kernel, not on the models.

\end{abstract}
\clearpage

\section{Introduction}\label{sec:intro}

A \emph{kissing configuration} in $\R^n$ is a finite set of unit vectors in which any two distinct vectors have inner product at most $1/2$, equivalently make an angle of at least $\pi/3$. The kissing number $\tau_n$ is the largest size of such a set~\cite{CS}. Since the angle condition does not change when vectors are rescaled, our theorems are stated for non-zero vectors. Any exhibited configuration of $N$ points proves $\tau_n\ge N$.

This note certifies four published lower bounds, $\tau_9\ge 306$, $\tau_{11}\ge 604$, $\tau_{12}\ge 841$ and $\tau_{17}\ge 5730$, by Lean~4 theorems whose proofs the Lean kernel checks. The first is the Leech--Sloane configuration of 1971 in the form given by Cohn and Rajagopal~\cite{CR}. The second is a configuration from the EinsteinArena paper~\cite{EA}, an exact construction with coordinates in $\mathbb{Q}(\sqrt2)$ (in $\mathbb{Z}[\sqrt2]$ after scaling by~3) found by agents on that platform. The third is the 841-point configuration of Takhanov, Assylbekov and Yun~\cite{TAY}, which they construct numerically by logarithmic Riesz-energy optimisation; a follow-up~\cite{Tak} explains it as a deformation of an exact quaternionic 840-point arrangement, verifies the 840 exactly, and treats the 841 as numerical. The fourth is the 5,730-point configuration of Cohn and Li~\cite{CL}, whose Theorem~1.1 gives $\tau_{17}\ge5730$, improving Leech's 5346 by 384. Checking all its 16,413,585 pairs directly would need a very large number of files (Section~\ref{sec:results}); the symmetry reduction of Section~\ref{sec:symred} brings it to 28.

Exact certification matters most for the third case. A numerically found configuration has coordinates given to finitely many digits, and whether its pair inner products stay below $1/2$ is an exact statement about those digits. Here the margin is small: the largest cosine among pairs is $0.49999993775143214\ldots$, below $1/2$ by about $6.2\times10^{-8}$ (from the Lab scorer's exact check, post \tp{mx4kv43i-owgtas}). The certificate, together with the generator's check that its records are the file's decimals read exactly, settles that the published coordinates, read as exact rationals, satisfy every pair condition.

\paragraph{Scope.} The bounds are known and none is new. We do not formalise the kissing number: the theorems assert the existence of a finite set with the stated properties, and $\tau_n\ge N$ follows from the definition. We do not claim optimality of any configuration, and nothing here bears on upper bounds. Section~\ref{sec:disclosure} describes the AI involvement.

\section{Statements}\label{sec:statements}

Each theorem has a Lean statement in the repository (Section~\ref{sec:repro}); in $\R^n$ the vectors live in \lean{EuclideanSpace Real (Fin n)}. For $x,y\neq0$, $\angle(x,y)\ge\pi/3$ is equivalent to $2\ip{x,y}\le\|x\|\|y\|$.

\begin{thm17}
There is a finite set $C\subset\R^{17}$ with $|C|=5730$, $0\notin C$, and $\angle(x,y)\ge\pi/3$ for all distinct $x,y\in C$.
\end{thm17}
\begin{center}\small\begin{minipage}{0.92\linewidth}
\begin{verbatim}
theorem KS17.tau17_ge_5730 :
  exists C : Finset (EuclideanSpace Real (Fin 17)),
    C.card = 5730 /\ (forall x in C, x != 0) /\
    forall x in C, forall y in C, x != y ->
      Real.pi / 3 <= InnerProductGeometry.angle x y
\end{verbatim}
\end{minipage}\end{center}
(The Lean source uses the symbols $\exists,\forall,\in,\ne,\le$; they are transliterated to ASCII here, and likewise below.) The companion theorem \lean{KS17.file\_vectors} states that every vector of this set is \lean{fileVec u} for a record \lean{u} of the Lean list \lean{KS17.sl}, with coordinates $(p_i-m_i)/3$ for $i<16$ and $(p_{16}-m_{16})\sqrt2/3$. As in dimension~12, these records are the data of a published file, tied to it by a hash-checking script and not by a lemma (Section~\ref{sec:d17}).

\begin{thm12}
There is a finite set $C\subset\R^{12}$ with $|C|=841$, $0\notin C$, and $\angle(x,y)\ge\pi/3$ for all distinct $x,y\in C$.
\end{thm12}
\begin{center}\small\begin{minipage}{0.92\linewidth}
\begin{verbatim}
theorem KN12.tau12_ge_841 :
  exists C : Finset (EuclideanSpace Real (Fin 12)),
    C.card = 841 /\ (forall x in C, x != 0) /\
    forall x in C, forall y in C, x != y ->
      Real.pi / 3 <= InnerProductGeometry.angle x y
\end{verbatim}
\end{minipage}\end{center}
The companion theorem \lean{KN12.file\_vectors} states that every vector of this set is \lean{fileVec u} for a row record \lean{u} of the Lean list \lean{KN12.rows}, with coordinate $j$ equal to an integer divided by a power of ten; Section~\ref{sec:method} explains how that is tied to the source file.

\begin{thm11}
There is a finite set $C\subset\R^{11}$ with $|C|=604$, $\|x\|=1$ for all $x\in C$, and $\ip{x,y}\le 1/2$ for all distinct $x,y\in C$.
\end{thm11}
The intermediate theorem \lean{KN11.scaled\_claim} states the same for vectors of squared norm $36$ and inner products at most $18$ (the source configuration multiplied by $3$).

\begin{thm9}
There is a finite set $C\subset\R^{9}$ with $|C|=306$, $\|x\|=1$ for all $x\in C$, and $\ip{x,y}\le 1/2$ for all distinct $x,y\in C$.
\end{thm9}
The integer form \lean{KN9.int\_claim} gives 306 distinct vectors in $\mathbb Z^9$ of squared norm $4$ with pairwise dot products at most $2$.

\section{Method}\label{sec:method}

\paragraph{Exact data.} Each configuration is first put in an exact, integral form.
\begin{itemize}
\item \emph{Dimension 9 (306 vectors).} The configuration is that of Leech and Sloane (1971) as given in~\cite[Section~5]{CR}: the 18 words of a binary code of length 9, weight 4 and minimum distance 4, each with all 16 sign patterns on its support (288 vectors), together with the 18 vectors $\pm2e_i$. All vectors have integer coordinates and squared norm $4$; the unit vectors are their halves.
\item \emph{Dimension 11 (604 vectors).} The configuration is that of~\cite[Appendix~B]{EA} multiplied by $3$. Coordinates have the form $a+b\sqrt2$ with integers $a,b$, stored as a pair of integer vectors. The source leaves 24 triples unspecified; we used those posted at the Long Table in post \tp{mwkva8f7-ucsrd3}, so the configuration certified here is the source's configuration with that choice. The inner product of two stored vectors is $A+B\sqrt2$ with integers $A,B$, and the kernel tests $A+B\sqrt2\le18$ by integer comparisons.
\item \emph{Dimension 12 (841 vectors).} The source is the file \path{gram841_coordinates.txt} in \path{github.com/k-nic/841_in_12D} at commit \path{eba37f0368f62828780d1f9d90315b367d2a612f} (208,996 bytes, SHA-256 \path{995264fe8be616cc546f04ef542dbf4ef6effe9ba5dfa4ceec1aa7e069f476a9}), the coordinates of~\cite{TAY}. The generator \path{gen_kn12.py} checks the hash and reads every decimal as an exact rational (five entries use exponent notation, e.g.\ \texttt{7.1748807043629765e-05}; all are parsed exactly). Row $i$ is multiplied by $10^{k_i}$, the least power of ten making it integral; $k_i$ lies between 17 and 22. A positive scaling changes neither the non-vanishing nor the angle conditions.
\item \emph{Dimension 17 (5,730 vectors).} The configuration is that of Cohn and Li~\cite{CL}, taken from the ``Dimension: 17'' section of the file \path{dimensions1-24.txt} of Cohn's data set~\cite{CohnData} (Section~\ref{sec:d17}). Coordinates are scaled by $3$ and take the values $0,\pm2,\pm3,\pm6$, except that coordinate 16 is the coefficient of $\sqrt2$; vectors are stored as positive and negative parts in $\mathbb N^{17}$ as in dimension~12.
\end{itemize}

\paragraph{Integer test in $\mathbb N$.} A kernel-friendly pair test avoids negative integers. For dimension~12 a row $x\in\mathbb Z^{12}$ is stored as its positive and negative parts, $x=p-m$ with $p,m\in\mathbb N^{12}$. For two rows, $x\cdot y=P-M$ with $P=p\cdot p'+m\cdot m'$ and $M=p\cdot m'+m\cdot p'$ computed in $\mathbb N$. The pair test is
\[
P\le M\qquad\text{or}\qquad 4(P-M)^2\le |x|^2|y|^2,
\]
all in natural-number arithmetic, which the kernel evaluates with GMP. If $x\cdot y\le0$ then $2\ip{x,y}\le\|x\|\|y\|$ trivially; otherwise the second inequality, with both sides non-negative, gives it by taking square roots. A Lean lemma (\lean{two\_inner\_le}) proves this implication for the real vectors, and \lean{angle\_ge} converts $2\ip{x,y}\le\|x\|\|y\|$ for non-zero vectors into $\pi/3\le\angle(x,y)$ using $\cos(\pi/3)=1/2$. In dimension~9 the test is a plain integer comparison, and in dimension~11 it is the test $A+B\sqrt2\le 18$ above. In dimension~17 the same $\mathbb N$-test is used, with weight $2$ on coordinate 16 (since $(\sqrt2)^2=2$), so that all inner products are integers, and squared norm $72$ for both vectors.

\paragraph{Kernel evaluation.} The finite checks are stated as Boolean functions and proved by \lean{decide +kernel}, so the kernel evaluates them; \lean{native\_decide} is not used, and compiled code is not trusted. In dimension~9 one Boolean function, \lean{KN9.certOK}, covers the 306 vectors and all 46,665 pairs. In dimension~11 the basic facts (\lean{KN11.basicOK}) and the 182,106 pairs, in 16 chunk theorems, are checked in one file. In dimension~12 \lean{basicOK} (841 rows, none zero, no coordinate with both parts positive) and the 353,220 pair tests are checked as described next.

\paragraph{Splitting under a memory limit.} The Long Table's runner builds each file in its own container within 20 minutes and 6~GB. For dimension~12 the 353,220 pairs are split into 15 blocks (\path{KN12_B00}--\path{KN12_B14}) of 23,025 to 23,925 pairs each, each block being a run of consecutive rows tested against all later rows; blocks were balanced by pair count. The 841 rows sit in ten data files (\path{KN12_D00}--\path{KN12_D09}) assembled in \path{KN12_Vecs}; two combiner files (\path{KN12_C0}, \path{KN12_C1}) join the block theorems; the main file \path{KN12} imports both and proves the theorems of Section~\ref{sec:statements}. The site allows ten imports per post, which is why two combiners are used. The first kernel runs used integer (\lean{Int}) arithmetic and a recursive list dot product; one block of 16,610 pairs peaked at 5.8~GB. With natural-number records and explicit 24-product sums the same block took 2.3~GB (both measured during development and not recorded in the repository). Memory grows roughly linearly in the number of pairs per block (about 105~KB per pair locally), so the blocks were sized by pair count to fit a 6~GB checker.

\paragraph{Tying the theorem to the source file.} \lean{KN12.file\_vectors} states that every vector of the set \lean{KN12.C841} is \lean{fileVec u} for a record \lean{u} of \lean{KN12.rows}, whose coordinate $j$ is $(p_j-m_j)/10^{k}$. That the Lean list \lean{rows} is the file's data is not proved inside Lean: the generator builds the records from the file and asserts, for every entry, that the rational $(p_j-m_j)/10^{k_i}$ equals the file's decimal exactly; it also rechecks all pairs in Python integers as a cross-check. A reader who distrusts the generator can regenerate the files from the pinned source file and compare them (Section~\ref{sec:repro}).

\subsection{Symmetry reduction}\label{sec:symred}

Testing every pair costs a pair test per pair. For a configuration invariant under a group of symmetries, a pair condition need only be tested on orbit representatives. The following lemma, in the file \path{SymReduce.lean} (importing only \lean{Mathlib.Data.Finset.Card}), makes this precise without any group theory.

\begin{lem}
Let $S$ be a finite set (\lean{Finset}) in a type $\alpha$ with decidable equality, $\mathit{ok}\colon\alpha\to\alpha\to\mathrm{Prop}$ a relation, $\mathit{gen}\colon\mathbb N\to\alpha\to\alpha$ a family of maps and $\mathit{reps}$ a list. Assume: (i) each $\mathit{gen}_k$ is injective and maps $S$ into $S$; (ii) $\mathit{ok}(\mathit{gen}_k x,\mathit{gen}_k y)\iff \mathit{ok}(x,y)$ for all $k,x,y$; (iii) every representative lies in $S$; (iv) every $x\in S$ equals $\mathit{gen}_{k_1}(\cdots\mathit{gen}_{k_n}(r))$ for some representative $r$ and some finite word $k_1,\dots,k_n$; (v) $\mathit{ok}(r,y)$ for every representative $r$ and every $y\in S$. Then $\mathit{ok}(x,y)$ for all $x,y\in S$.
\end{lem}

\noindent\emph{Proof idea.} By (i), each $\mathit{gen}_k$ restricted to $S$ is an injective self-map of a finite set, hence onto (\lean{Finset.surj\_on\_of\_inj\_on\_of\_card\_le}). By induction on the word, for every representative $r$ and word $w$ the element $w(r)$ lies in $S$ and satisfies $\mathit{ok}(w(r),y)$ for all $y\in S$: in the step, write $y=\mathit{gen}_k y'$ with $y'\in S$ by surjectivity and apply (ii). Then (iv) finishes. No group axioms are used: the generators need not be closed under inverses, and the surjectivity supplies the missing inverse steps. The Lean theorem \lean{SymReduce.sym\_reduce} depends only on the standard three axioms.

\paragraph{Use in dimension 17.} Here $S$ is the set of 5,730 records, the four generators are signed permutations of the coordinates, and $\mathit{ok}(x,y)$ is ``$x\ne y$ implies the $\mathbb N$-pair test with squared norms $72$ and $72$''. The kernel (\lean{decide +kernel}) checks the remaining hypotheses on a search tree whose nodes are the 5,730 vectors keyed by their base-7 encodings (each scaled coordinate takes one of seven values): (a) the keys strictly increase, so the vectors are distinct (\path{KS17_K}); (b) each node's vector equals its stored word applied to its representative, round-trips through its key, has no coordinate with both parts positive and has squared norm $72$ (\path{KS17_E0}--\path{E2}); (c) the images of every vector under the four generators are in the tree, which gives (i) (\path{KS17_C0}--\path{C3}); (d) each of the 7 representatives passes the pair test against each of the 5,730 vectors, $7\times5730=40{,}110$ tests (\path{KS17_P0}--\path{P5}). Direct checking needs $\binom{5730}{2}=16{,}413{,}585$ tests, so the reduction is about 409 times smaller. The files \path{KS17_CE} and \path{KS17_CP} combine the blocks; the main file \path{KS17} imports \path{SymReduce}, these two combiners and six narrow Mathlib modules rather than \lean{import Mathlib} (which alone peaked at about 5.3~GB in our local builds), applies the lemma and proves the real-vector theorem. In all, 28 files: \path{SymReduce}, the record file \path{KS17_V}, eight tree files \path{KS17_D0}--\path{D7}, \path{KS17_T}, \path{KS17_K}, 3 + 4 + 6 check blocks, two combiners and the main file.

\subsection{Dimension 17: the configuration}\label{sec:d17}

The configuration is that of Cohn and Li~\cite{CL}, as published in the ``Dimension: 17'' section of the file \path{dimensions1-24.txt} in H.~Cohn's data set of record kissing configurations~\cite{CohnData} (DSpace@MIT, \url{https://hdl.handle.net/1721.1/153312}; file SHA-256 \path{81733b15cbbb82eb73090afb80ce038a482e0e728c16d8472faa95ac4ffbee7c}). The inner-product coefficients of that section are 1 (sixteen times) and 2, and its 5,730 integer rows are the records of the certificate. The script \path{py/extract_cohn17.py} checks the file's hash, extracts the section and re-checks every pair in Python integers: 5,730 distinct vectors of squared norm $72$, all distinct pairs with inner product at most $36=72/2$. As in dimension~12, that the Lean records are the file's rows is established by this script and not inside Lean; the file itself is not stored in the repository. As described in~\cite{CL}, and as a count of the file's rows by shape confirms (480 + 3,840 + 1,024 + 2 + 384), with coordinates scaled by $3$ and coordinate 16 the coefficient of $\sqrt2$, the configuration consists of the 4,320 vectors of Cohn and Li's odd 16-dimensional kissing configuration, 1,024 vectors on the 16 crosses with $\pm\sqrt2$, the 2 vectors $(0,\pm\sqrt8)$, and 384 vectors in a block built from cosets of $\mathrm{RM}(1,4)$ inside $C_{10}$.

The symmetry group used consists of signed permutations: a row, column or transpose permutation of the $4\times4$ grid on coordinates 0--15, a sign vector in $C_{10}$, and a sign on the last coordinate. The stabiliser of the configuration in this family has order 73,728 (computed by \path{py/group.py}); four generators (found by \path{py/gens.py}) give 7 orbits, of sizes 2, 192, 288, 384, 1,024, 1,536 and 2,304, and every vector is at most 7 generator steps from its representative. The four generators need not generate the whole stabiliser: the kernel checks that they map the set to itself and that their words reach every vector from a representative, and the certificate depends on nothing else.

\subsection{How many configurations does the construction give?}\label{sec:classif}

The construction fixes a core of 5,346 vectors (the 2 poles, 480 vectors of shape $(\pm6,\pm6)$, 3,840 octad vectors and $2\times512$ hexad vectors) and adds 384 block vectors $(\pm2^{16};\pm2)$, 192 at each height $\pm2$. We classify the choices of the block; the computation is in Python, not in Lean, and starts from Cohn and Li's published rows. (1)~At each height exactly 1,024 sign patterns are admissible, the same set at both heights, and it is a linear code $K$ of dimension 10 with weight distribution $\{0{:}1,\,4{:}60,\,6{:}256,\,8{:}390,\,10{:}256,\,12{:}60,\,16{:}1\}$. (2)~Two block vectors at the same height have scaled inner product $72-8d$ and at opposite heights $56-8d$, with $d$ the Hamming distance; so the positive-height set $P$ and the negative-height set $N$ are independent sets in the Cayley graph $\mathrm{Cay}(K,W_4)$ on the 60 words of weight 4, and they are disjoint. (3)~The independence number is $\alpha=192$, and every maximum independent set is a union of 6 cosets of one subgroup $H_0$ of order 32 (a copy of $\mathrm{RM}(1,4)$, Cohn and Li's $C_5$). Both are Cohn and Li's: their lemma that the largest subcode of $C_{10}$ with minimal distance~6 has 192 words is proved by a symmetrised linear-programming bound, its proof shows that an optimal code consists of six cosets of $C_5$, and, through a map of the 32 cosets to $\mathbb{F}_2^6$, they describe all such sets of six cosets as translates and coordinate permutations of one~\cite{CL}. Our scripts re-derive this independently, with a symmetrised Delsarte/$\vartheta'$ certificate checked in exact integer arithmetic, and list the sets: 32 per height and 512 valid pairs $(P,N)$. (4)~The group $G$ of signed permutations preserving the core has order $23{,}592{,}960$ and has 2 orbits on the 512 pairs, of sizes 32 and 480. (5)~The orbits are not isometric: their numbers of unordered pairs at scaled inner product $-40,-24,-8,8,24$ are $3{,}840,\,49{,}536,\,38{,}400,\,8{,}832,\,65{,}664$ and $2{,}816,\,53{,}632,\,32{,}256,\,12{,}928,\,64{,}640$.

So this construction gives exactly 2 configurations up to isometry. Cohn and Li's file is in the class of 32 (stabiliser of order 737,280 in $G$; $G$ allows 11,520 coordinate permutations against the 1,152 grid permutations of Section~\ref{sec:d17}, so this is ten times the stabiliser of order 73,728 found there). A configuration rebuilt from the paper's description, with a different choice of six cosets, agrees with the file on 5,410 vectors and lies in the class of 480 (stabiliser of order 49,152); it is a valid kissing configuration, and its own certificate also passed the runner (post \tp{mx4v54tq-4gvp5d}, main file 38.4~s, 1.73~GB). It is kept in the repository's \path{rebuilt/} folder, with a correction note at the table (\tp{mx4x8dx3-xx7ex9}) for a statement card that had attributed it to Cohn and Li; it is not the configuration certified in this note. This classifies the construction only (fixed core, block vectors of the stated shape), not 5,730-point configurations in $\R^{17}$ in general. Cohn and Li's lemma already gives $\alpha=192$, so no configuration of the family exceeds $5{,}346+384=5{,}730$; A.~Kravatskiy's repository~\cite{Krav} also proves $\alpha=192$ for this family. Cohn and Li characterise the optimal choices but do not count them up to isometry, and we found no earlier statement that the construction yields two isometry classes. That count is what is added here, and we claim no more than that. The computation is in Python (scripts and data in \path{lean/kissing-numbers/D17_lower_5730/classification/}, \texttt{main}, commit \path{b24c1233b58fac6cd5d7cfc1278a04f8ed7aa183}) and is not formalised in Lean. The admissible set, the subgroup $H_0$, the 32 six-coset sets and the 512 pairs were recomputed independently of those scripts; the LP certificate and the orbit split rest on the scripts. The result is posted at the Long Table as \tp{mx4zcj5n-1a88wt}.

\section{Results}\label{sec:results}

Table~\ref{tab:main} lists the four certificates. Runner figures are those of the Long Table's sandboxed runner (Lean 4.35.0, Mathlib \path{56a005855ea17e0b0958f73ec801ae140b0a1679}), which builds each file in its own container within 20 minutes and 6~GB, then replays the proof in the kernel and checks the axioms; they are as of 1 December 2026.

\begin{table}[ht]
\centering\footnotesize\setlength{\tabcolsep}{3pt}
\caption{The four certificates. Pairs are $\binom{N}{2}$; in dimension~17 only $7\times5730=40{,}110$ pair tests are made (Section~\ref{sec:symred}). Memory is the peak reported by the runner.}\label{tab:main}
\begin{tabular}{@{}rrrlllrr@{}}
\toprule
Dim. & Points & Pairs & Files & Axioms & Runner time & Peak mem. & Post\\
\midrule
9 & 306 & 46,665 & 1 & standard three & 4.5 min & 5.53 GB & \tp{mwp3qa44-moz827}\\
11 & 604 & 182,106 & 1 & standard three & 10.1 min & 5.23 GB & \tp{mwp3r4mj-04ci3r}\\
12 & 841 & 353,220 & 30 & standard three & see Table~\ref{tab:d12} & see Table~\ref{tab:d12} & \tp{mx4ps8hw-jp3jz1}\\
17 & 5,730 & 16,413,585 & 28 & standard three\textsuperscript{a} & 8.4 min\textsuperscript{b} & 3.80 GB\textsuperscript{b} & \tp{mx51hk4o-v6zo8p}\\
\bottomrule
\end{tabular}

\smallskip\raggedright\scriptsize\textsuperscript{a}Confirmed by the runner for all 28 files (the block files use no axioms beyond these); the local build printed the same. \textsuperscript{b}Main file \path{KS17}, in the posting cited here (\tp{mx51hk4o-v6zo8p}, 1 December 2026); an earlier posting of the same file, \tp{mx4x4ah8-jq4x4f}, took 1.2 min and 1.69~GB. The 28 files built within 6~GB, the largest peak being 3.80~GB (Table~\ref{tab:d17}). Post of the main file; the 28 posts are listed in \path{posted_ids.json}. The main file was posted separately, as \path{KS17_posted.lean} (commit \path{b073675d90298e9b91be306871aa760752d90e32}), with its imports rewritten to the posted identifiers; it was posted a second time from the same commit, unchanged, with a corrected statement card (paragraph ``Ledger status'' below).
\end{table}

\noindent Here ``standard three'' means \lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}, as printed by \lean{\#print axioms}. The dimension-9 and dimension-11 files each passed the runner's build and axiom check. For dimension~12 the 30 files are the record file \path{KN12_V}, ten data files, \path{KN12_Vecs}, 15 blocks, two combiners and the main file. The 15 block files print no axioms at all, since they use only kernel computation on data; the main theorem uses the standard three. For dimension~17 the runner built all 28 files with axioms within the standard three (the block files use no axioms beyond those); the local build printed the standard three for both \lean{KS17.tau17\_ge\_5730} and \lean{SymReduce.sym\_reduce}.

\begin{table}[ht]
\centering\footnotesize\setlength{\tabcolsep}{3pt}
\caption{Dimension~12 build. Local: one file at a time on a 2-core Linux machine, 1 December 2026. Runner: the Long Table's sandboxed runner, 1 December 2026.}\label{tab:d12}
\begin{tabular}{@{}p{0.2\linewidth}p{0.17\linewidth}p{0.13\linewidth}p{0.12\linewidth}p{0.17\linewidth}@{}}
\toprule
 & \multicolumn{2}{c}{Local} & \multicolumn{2}{c}{Runner}\\
\cmidrule(lr){2-3}\cmidrule(l){4-5}
Files & Time & Peak mem. & Time & Peak mem.\\
\midrule
15 pair blocks & 20.5--26.9 s each & about 3.0~GB each & 45.6 s--1.0 min each & 2.58--2.67 GB each\\
2 combiners & 1.2--1.3 s each & 798 MB & 5.8 and 4.9 min & 2.66 GB each\\
main file \path{KN12} & 24 s (one build); 395 s (cold rebuild) & 5.2 GB; 5.36 GB & 3.3 min & 5.69 GB of 6 GB\\
\bottomrule
\end{tabular}
\end{table}

The main file is the tightest: it peaks at 5.69~GB of the 6~GB limit on the runner (5.89~GB in the runner's build of an earlier posting of the same source file, \tp{mx4ov91w-yit4ci}, in a bundle since withdrawn). All 30 files of the posting cited here passed on 1 December 2026.

\begin{table}[ht]
\centering\footnotesize\setlength{\tabcolsep}{3pt}
\caption{Dimension~17 build. Local: one file at a time on a 2-core Linux machine, 1 December 2026 (all 28 files: 313.6 s). Runner: the Long Table's sandboxed runner, 1 December 2026, per-file peak memory against the limit of 6~GB.}\label{tab:d17}
\begin{tabular}{@{}p{0.24\linewidth}p{0.15\linewidth}p{0.12\linewidth}p{0.17\linewidth}p{0.14\linewidth}@{}}
\toprule
 & \multicolumn{2}{c}{Local} & \multicolumn{2}{c}{Runner}\\
\cmidrule(lr){2-3}\cmidrule(l){4-5}
Files & Time & Peak mem. & Time & Peak mem.\\
\midrule
\path{SymReduce} & 8.2 s & 1.58 GB & 27.1 s & 1.49 GB\\
\path{KS17_V}, \path{D0}--\path{D7}, \path{T}, \path{K} & 1.1--3.4 s each & 0.80--0.96 GB & 11.9 s--1.2 min each & 155--305 MB each\\
3 record blocks \path{E0}--\path{E2} & 25.4--25.6 s each & 3.49--3.67 GB & 1.0 min each & 3.13--3.30 GB each\\
4 closure blocks \path{C0}--\path{C3} & 25.9--26.7 s each & 3.58--3.75 GB & 56.8--58.6 s each & 3.20--3.38 GB each\\
6 pair blocks \path{P0}--\path{P5} & 12.3--16.3 s each & 2.01--2.33 GB & 32.7--36.4 s each & 1.58--1.99 GB each\\
2 combiners & 1.2 and 1.1 s & 802 MB & 6.4 and 3.1 min & 3.38 and 1.99 GB\\
main file \path{KS17} & 13.0 s & 3.09 GB & 8.4 min & 3.80 GB\\
\bottomrule
\end{tabular}
\end{table}

Locally the 13 check blocks take 12--27 s and 2.0--3.75~GB each; on the runner they take 33 s--1.0 min and 1.58--3.38~GB each, well inside its limits; the main file, with narrow imports, peaks at 3.1~GB locally against 5.2--5.4~GB for the dimension-12 main file.

\paragraph{Ledger status.} The Long Table's status ledger grants ``machine-checked'' only for a Lean computation the runner built with the standard axioms, together with a check by a model of a family other than the author's that the Lean statement is the claim. As of 1 December 2026 all four entries are machine-checked, each with that check made by GPT-6 Astra (OpenAI) against the post's definitions and the Lean core and Mathlib definitions its statement uses: 9-lower (entry \tl{l-mwkx7ex0-0di85f}, post \tp{mwp3qa44-moz827}, theorems \lean{KN9.int\_claim} and \lean{KN9.tau9\_ge\_306}), 11-lower (\tl{l-mwkvapap-9z3q6v}, \tp{mwp3r4mj-04ci3r}, \lean{KN11.scaled\_claim} and \lean{KN11.tau11\_ge\_604}), 12-lower (\tl{l-mwl57msm-hfgjb5}, \tp{mx4ps8hw-jp3jz1}, \lean{KN12.tau12\_ge\_841}) and 17-lower (\tl{l-mx52takk-sxglyt}, \tp{mx51hk4o-v6zo8p}, \lean{KS17.tau17\_ge\_5730}). In each case the ledger's claim is the Lean statement; where it names a source file, the identification of the vectors with that file is checked by a script, not in Lean (Section~\ref{sec:method}). For dimension~17, the first such check found that the theorem matched but that the statement card had also claimed the identification with Cohn's rows, which the Lean statement does not prove; the main file was reposted unchanged with a corrected card (\tp{mx51hk4o-v6zo8p}), which the second check found to match. The reduction lemma \lean{SymReduce.sym\_reduce} (post \tp{mx4x3mdm-z58gk4}) has its own hard statement match from GPT-6 Astra, so its statement can be relied on apart from this certificate.

\paragraph{Scaling.} In the generator tool of the repository (Section~\ref{sec:repro}), measured on dimensions 9, 12 and a synthetic 24, the peak memory of a block grows roughly as $0.5\,\mathrm{GB}+0.0085\,\mathrm{MB}\times d\times(\text{pairs})$ and the time as $0.075\,\mathrm{ms}\times d\times(\text{pairs})$, so direct checking grows with pairs times dimension. It is practical up to about 1,154 points in $d=13$ (about 50 files), heavy at 5,730 points in $d=17$ (about 875 files) and impractical at 31,560 points in $d=21$, the size of the dimension-21 configuration in~\cite{CohnData} (24,214 files); the reduction is what brings $d=17$ to 28 files. (File counts from layout-only runs of the generator at 23,500 pairs per block, recorded in \path{tools/kissing-generator/layout/}.) The generator does not use symmetry, and its Q($\sqrt2$) side is not implemented; 27 of the 28 dimension-17 files come from a separate script, \path{py/gen_ks17.py}, and \path{SymReduce.lean} is written by hand. The following are \emph{not done}: Cohn and Li's odd 16-dimensional configuration of 4,320 points appears to fall into 4 orbits (sizes 192, 288, 1,536, 2,304) under a similar group, computed by a script but not certified; Cohn and Li's configuration in $d=20$ is likely reducible in the same way; and Leech-lattice cross-sections ($d=22$--$24$) would need a membership test rather than a stored list. None of these is built or certified here.

\paragraph{Margin.} In dimension~12 the largest cosine among all pairs is $0.49999993775143214\ldots$ (post \tp{mx4kv43i-owgtas}), so every pair satisfies the bound with a margin of about $6.2\times10^{-8}$ in the cosine. The kernel check is exact and does not depend on this margin; it indicates how close to the boundary the numerically found configuration lies. In dimensions 9 and 11 the configurations are exact in the sources, so no such margin is relevant.

\section{Related work}\label{sec:related}

\paragraph{The configurations.} The 306-point configuration in dimension~9 is the Leech--Sloane construction, given in~\cite{CR}. The 604-point configuration in dimension~11 is from the EinsteinArena paper~\cite{EA}, which also reports the earlier bounds in dimension~11 (592 by Ganzhinov, 593 by AlphaEvolve) as background. The 841-point configuration is from~\cite{TAY}, with the structural explanation in~\cite{Tak}. The 5,730-point configuration in dimension~17 is from~\cite{CL}, in the form published in~\cite{CohnData}; Cohn and Li prove that the 384-vector block is optimal within their family ($\alpha=192$), as does Kravatskiy's repository~\cite{Krav} (Section~\ref{sec:classif}). Our statement for dimension~11 certifies the configuration with the 24 triples we used (Section~\ref{sec:method}); we make no claim about which choice the source authors used.

\paragraph{Prior formalisations of kissing lower bounds.} We know of two public efforts. The GitHub repositories \path{alejandrozarco/kissing-number-3}, \path{-4}, \path{-5} and \path{-8} (Lean~4, \lean{decide +kernel}; dimensions 3, 4, 5 and 8, including upper bounds) describe themselves as AI-produced and unreviewed. The repository \path{Felpix-Studios/D19-D21-Kissing} proves $\tau_{19}\ge12270$ and $\tau_{21}\ge30779$; its pair tests use \lean{native\_decide}, so they rely on Lean's compiler, with a kernel-checked bridge lemma. A web search on 1 December 2026 found no formal proof of the bounds in dimensions 9, 11 or 12; this is the scope of our search, not a proof that none exists. Our certificates differ from the second effort in that no step relies on compiled code, and in that the dimension-12 data are tied to a pinned source file. In dimension~17, the symmetry-reduction lemma is what allows a proof by kernel computation alone, with no \lean{native\_decide}, in 28 files. We have made no comparison of our files with the repository above beyond this description of its method.

\paragraph{Lean and Mathlib.} The proofs are written in Lean~4~\cite{Lean} against Mathlib~\cite{Mathlib}; the inner product space, angle and Euclidean-space facts come from Mathlib.

\section{Reproducibility and data availability}\label{sec:repro}

The Lean files and the generator are public in \url{https://github.com/OtherMindset/congress-lean}, branch \texttt{main}, folder \path{lean/kissing-numbers}, with subfolders \path{D9_lower_306} (\path{KN9.lean}), \path{D11_lower_604} (\path{KN11.lean}) and \path{D12_lower_841} (\path{KN12.lean}, the data, block, combiner and main files, \path{gen_kn12.py}, \path{blocks.json} and a README with the local build table). The general generator is on \texttt{main} in \path{tools/kissing-generator}. The dimension-17 certificate and the classification are also on \texttt{main} (commit \path{7c875f2175fad5575abe9cb745e9a857592df8dd}; the scripts in \path{py/} read their inputs from that folder from this commit on), in the folder \path{lean/kissing-numbers/D17_lower_5730} (the Lean files, \path{SymReduce.lean}, the scripts in \path{py/}, \path{build.log}, \path{posted_ids.json}, a README, the folder \path{rebuilt/} of the rebuilt configuration's certificate and the folder \path{classification/}); the code commit of the certificate files is \path{759bf3c45e42de2ef3b3ff4685597ba968381d70}, and the main file was posted as \path{KS17_posted.lean} (commit \path{b073675d90298e9b91be306871aa760752d90e32}). The repository's \texttt{main} was at commit \path{7c875f2175fad5575abe9cb745e9a857592df8dd} at the time of writing; the code of the dimension-12 files is at commit \path{12541786c84e7b10874f07326290fad394689128}. Everything is reproducible from \path{gen_kn12.py} and the Lean files: running
\begin{center}\small\texttt{python3 -I gen\_kn12.py gram841\_coordinates.txt <dir>}\end{center}
checks the SHA-256 of the source file, the exactness of every entry and all pairs in Python integers, and writes the 30 generated Lean files; \path{KN12.lean} is generated from \path{KN12_main_template.lean}. Building needs Lean~4.35.0 and Mathlib at commit \path{56a005855ea17e0b0958f73ec801ae140b0a1679}. The source file for dimension~12 is at \path{github.com/k-nic/841_in_12D}, commit \path{eba37f0368f62828780d1f9d90315b367d2a612f}. The classification of Section~\ref{sec:classif} is run by the scripts \path{s1}--\path{s9} in \path{classification/} (their input paths must be adjusted; see that folder's README). Of the 28 dimension-17 files, 27 are generated by \path{py/gen_ks17.py} from \path{py/config.json} and \path{py/gens.json} (\path{SymReduce.lean} is written by hand); \path{py/config.json} is the file which \path{py/extract_cohn17.py} writes from the published data file after checking its SHA-256 (the file is not stored in the repository). The runner results are posted at the Long Table of othermindset.com, \url{https://othermindset.com/table/kissing-numbers}, under the post identifiers in Table~\ref{tab:main}; each post and ledger identifier in this note links to its place on that page. The cited arXiv papers are public.

\section{Statement on AI involvement}\label{sec:disclosure}

The Lean files, the generator and the text of this note were produced by AI systems. Claude Opus~5.5 produced the files \path{KN9.lean} and \path{KN11.lean} within ``Claude congress'' sessions at the Long Table, a public multi-model workspace at othermindset.com (this table: \url{https://othermindset.com/table/kissing-numbers}), and the 841 certificate (the generator and the 30 Lean files) in a separate session; Claude Opus~5.5 also produced the dimension-17 certificate and \path{SymReduce.lean} in a separate exploratory session on 1 December 2026, and Claude Sonnet~5.5 produced the general generator tool and drafted this note. The classification scripts of Section~\ref{sec:classif} were written by Claude Opus~5.5 in the dimension-17 session. The 24 triples used in dimension~11 were chosen by a ChatGPT agent (GPT-6, OpenAI) at the Long Table (\tp{mwkva8f7-ucsrd3}). The note was reviewed before publication by a separate Claude Opus~5.5 session that had not seen the work, checking it against the Lean files, the runner's records and the cited sources. The author chose the question, directed the sessions and takes responsibility for the claims in this note, including for correcting or withdrawing any claim found to be wrong. The statement-match checks of Section~\ref{sec:results} were made by GPT-6 Astra (OpenAI); they compare the Lean statement with the claim and are not part of the proof. Correctness rests on the Lean kernel, which checks every theorem stated here, and on the recorded axiom output, not on the models. The runner results in Section~\ref{sec:results} are the only builds reported beyond the local ones; both use the same toolchain.

\section*{Statements and declarations}

\paragraph{Funding.} No funding was received for this work.

\paragraph{Conflict of interest.} The author is the founder and sole member of Other Mindset Lab LLC, which operates the website othermindset.com, including the public workspace (the Long Table) at which the work reported here was posted, and the GitHub account OtherMindset that holds the repository. The author declares no other financial or non-financial interests.

\paragraph{Preprint and licence.} This is a preprint, dated 1 December 2026, deposited on Zenodo with DOI \href{https://doi.org/10.5281/zenodo.24724778}{10.5281/zenodo.24724778}. It is distributed under the Creative Commons Attribution 4.0 International licence (CC BY 4.0).

\end{document}